\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}

\newcommand{\theoremword}{Theorem}
\newcommand{\lemmaword}{Lemma}
\newcommand{\propositionword}{Proposition}
\newcommand{\corollaryword}{Corollary}
\newcommand{\definitionword}{Definition}
\newcommand{\remarkword}{Remark}
\newcommand{\exampleword}{Example}

\newcommand{\shorttitle}{Discriminant Divisibility and Metric Realizations}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=26mm,
  headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{array,booktabs,enumitem,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Chunqing Liu, Chuyu Liu},
  pdfkeywords={arithmetic tensor geometry, exact catalysis, quadratic algebra,
  discriminant, denominator spectrum, directed pseudometric, cut cone}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\numberwithin{table}{section}
\numberwithin{figure}{section}
\newtheoremstyle{paper}{0.65em}{0.55em}{\normalfont}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{paper}
\newtheorem{thm}{\theoremword}[section]
\newtheorem{lem}[thm]{\lemmaword}
\newtheorem{prop}[thm]{\propositionword}
\newtheorem{cor}[thm]{\corollaryword}

\newtheorem{rem}[thm]{\remarkword}
\newtheorem{exam}[thm]{\exampleword}

\setlist{leftmargin=2.0em,itemsep=0.25em,topsep=0.4em,parsep=0pt}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}
  }
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb Z_{>0}}

\newcommand{\tens}{\boxtimes}
\newcommand{\allD}{\mathcal D}
\newcommand{\distc}{d_{\rm cat}}
\newcommand{\Dmin}{D_{\min}}

\newcommand{\NN}{\mathbb Z_{\ge0}}

\newcommand{\ar}[1]{\xrightarrow{\rm cat}_{#1}}

\hypersetup{pdftitle={Discriminant Divisibility in Quadratic Tensor Catalysis and Finite Metric Realizations}}
\title{Discriminant Divisibility in Quadratic Tensor Catalysis\\
  and Finite Metric Realizations}
\author{Chunqing Liu\qquad Chuyu Liu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For the multiplication tensor $X_m$ of $\Z[u]/(u^2-u-m)$, $m\ge0$, we determine every common denominator permitting exact conversion into $X_n$ when one may borrow any finite nonzero integer catalyst and must return it entry by entry. Writing $s=4m+1$ and $t=4n+1$, feasibility at denominator $D$ is equivalent to $s\mid D^3t$ and $t\mid D^6s$. The two exponents arise from the action of a witness on two finitely generated groups of contraction values. Algebraic-integer matrices give integral witnesses, including at the prime $2$. Suitable quadratic products give exact weighted Hamming distances, whose common-scale closure is the finite $L_1$ pseudometric cone. Positive diagonal tensors of format $n\times n\times n$ realize every integer directed pseudometric on $n$ labels; their scaled closure is the full directed pseudometric cone. We also characterize all positive tables $\delta$ realizable as complete principal denominator spectra: the conditions are $\delta(x,x)=1$ and $\delta(x,z)\mid\delta(x,y)\delta(y,z)$. A single format $n\times R\times R$, chosen before the table, suffices with $R\le4n^2$ and coefficients bounded by $(\max\delta)^3$.
\end{abstract}

\section{Introduction}\label{sec:introduction}
Consider the multiplication table of a free quadratic integer algebra. Over a splitting field it becomes coordinatewise multiplication. Over the integers, the change of coordinates has a cost. A catalyst permits a larger change of coordinates, but it must be returned exactly. The question is whether its unknown format can conceal the denominators forced by the discriminant.

We use the one-copy model and coefficient convention of \cite[Section~1.1, (1.1)--(1.2)]{liuliu2026}. For integer tensors $X,Y$ of the same format, write $X\ar{D}Y$ if there are a nonzero finite integer tensor $K$ and three integer square matrices such that
\begin{equation}\label{eq:witness}
(F_1\otimes F_2\otimes F_3)(X\tens K)=D^3(Y\tens K),\qquad D\in\N.
\end{equation}
Here $\tens$ pairs corresponding sites. The matrices may be singular and may mix the original and auxiliary coordinates. Each rational operation $F_i/D$ has denominator dividing $D$; the denominator need not be minimal. The tensor $K$ on the two sides is identical, including its basis and coefficients.

Let $\allD(X,Y)$ be the feasible positive denominators. When it is nonempty, put
\begin{equation}\label{eq:cost}
\Dmin(X,Y)=\min\allD(X,Y),\qquad \distc(X,Y)=\log_2\Dmin(X,Y).
\end{equation}
An empty spectrum has cost $+\infty$. Composition multiplies denominators, so $\distc$ satisfies the directed triangle inequality. It can be asymmetric, and different tensors can have cost zero in both directions.

\subsection{Discriminants and direction}
Put $A_m=\Z[u]/(u^2-u-m)$ and let $X_m$ be its multiplication tensor in the basis $(1,u)$. We allow every $m\in\NN$. The rational algebra may be split; no nonsquare or maximal-order hypothesis is imposed. Theorem~\ref{thm:quadratic} proves
\begin{equation}\label{eq:intro-law}
\allD(X_m,X_n)=\{D\in\N:4m+1\mid D^3(4n+1),\quad 4n+1\mid D^6(4m+1)\}.
\end{equation}
Common prime factors cancel before the remaining exponents are rounded. For example, the least denominators from discriminant $81$ to discriminant $1$ and in the reverse direction are $9$ and $3$.

To see why the exponents differ, compare $X_m$ first with the unit
diagonal tensor. A witness at integral scale $h$ acts on contraction
values of the catalyst. In one direction multiplication by $h/s$
preserves the group generated by pure values. In the other direction
multiplication by $h/\sqrt{s}$ preserves a group containing the first, formed from
all selected parts. Both groups are nonzero and finitely generated
over $\Z$, so the respective multipliers are algebraic integers.
Tensoring the witness with itself gives the sharp reverse bound between
two quadratic orders. For sufficiency we construct algebraic-integer
matrices and replace their entries by integer multiplication matrices.
A monic quartic handles the half-difference even when both reduced
discriminants are $3$ modulo $4$.

\subsection{From conversion costs to finite geometry}
There are two realization problems: prescribing a least denominator and prescribing every feasible denominator. We treat both. For pairwise coprime squarefree discriminants, binary choices between quadratic and split multiplication give exact weighted Hamming costs (Theorem~\ref{thm:hamming}). Their positive common rescalings are dense in the finite $L_1$ pseudometric cone (Theorem~\ref{thm:l1}). The arithmetic point is that the cut weights arise from actual tensor conversions and remain exact in the presence of every finite catalyst.

Positive diagonal tensors realize every integer directed pseudometric on $n$ labels in format $n\times n\times n$ (Theorem~\ref{thm:integer-directed}). One positive scale per distance matrix approximates every real directed pseudometric, keeping this format fixed (Theorem~\ref{thm:real-directed}). Thus the $L_1$ restriction comes from the chosen quadratic family rather than from exact arithmetic catalysis itself.

Finally, Theorems~\ref{thm:principal} and~\ref{thm:fixed-format} show that a positive integer table is realizable as $\allD(T_x,T_y)=\delta(x,y)\N$ exactly when
\begin{equation}\label{eq:intro-divisibility-triangle}
\delta(x,x)=1,\qquad \delta(x,z)\mid\delta(x,y)\delta(y,z).
\end{equation}
The format $n\times R\times R$, with $R\le4n^2$, can be chosen before $\delta$; coefficients are at most $(\max\delta)^3$. This specifies the whole spectrum, not only the numbers $\log_2\delta(x,y)$.

\subsection{Relation to previous work}
Strassen's theory organizes tensor restriction, direct sum and tensor product through an asymptotic spectrum \cite{strassen1988}. Catalytic conversion and cancellation have an abstract formulation in ordered commutative monoids \cite[Section~4]{fritz2017}. Arithmetic tensor geometry adds arithmetic costs and simultaneous approximation questions \cite{openai2026}. We fix one copy, zero error and the common denominator in \eqref{eq:witness}.

The number-field results in \cite[Theorems~2.1, 4.9 and 5.1]{liuliu2026} concern weighted direct sums over a fixed order. The equivariant matching theorem there has splitting and coprimality hypotheses. Here the two quadratic orders may differ, and the criterion includes all discriminant primes.

For one ordered pair, \cite[Theorem~1.1]{liuliu2026spectra} classifies exponent slices supported on a prescribed finite set of primes. Its Theorem~1.2 also tests arbitrary denominators for a particular diagonal pair, and its Lemma~3.1 obtains a common divisibility matching from an arbitrary catalyst. In the two-prime example of Corollary~4.2, even a single pair can have a nonprincipal spectrum. Our question is which principal spectra can be prescribed \emph{simultaneously} for all ordered pairs of one family. The same tensor represents a label in every comparison. The proof uses dimensions of identity blocks to force the desired coordinate at every prime, independently of the denominator.

Bhargava identifies the common discriminant of the three quadratic forms of an integer cube and classifies nondegenerate $\mathrm{SL}_2(\Z)^3$ orbits by balanced ideal triples in oriented quadratic rings \cite[Section~2.1 and Theorem~11]{bhargava2004}. This explains the classical role of the discriminant, but a relative-invariant identity for a single cube does not cancel an auxiliary tensor of unknown format. Alasmari's integral restriction theorem for diagonal tensors has a source-length hypothesis and no unknown catalyst \cite[Theorem 1.1]{alasmari2026}. 

Recent work on exact tensor catalysis establishes computational universality in characteristic zero and parameter universality over algebraically closed fields of characteristic zero. It also proves undecidability for a binary family over every nonzero commutative ring with identity, including $\Z$ \cite[Theorems A--C]{barez2026}. Our universality statement instead prescribes every ordered pair of a finite family and every common integer denominator, with an explicit format bound.

The directed distance coordinates below have the familiar form of the Yoneda embedding for generalized metric spaces \cite[pp.~146--154]{lawvere1973}. Finite $L_1$ pseudometrics and cut cones are classical \cite[Theorem 4.2.6]{dezaLaurent1997}. Neither that correspondence nor the pentagonal inequality is claimed as a new metric theorem. Our results encode these structures by integer tensors and establish their exact costs against arbitrary catalysts.

\section{Exact conversion and selected summands}\label{sec:preliminaries}
All tensor spaces have finite ordered bases. A bilinear map with coefficients $T_{abc}$ satisfies $f_T(e_a,e_b)=\sum_c T_{abc}e_c$. Its coefficient action is therefore
\begin{equation}\label{eq:coefficient-convention}
f_{(F_1\otimes F_2\otimes F_3)T}(x,y)=F_3 f_T(F_1^{\rm T}x,F_2^{\rm T}y).
\end{equation}
We also regard $T$ as the trilinear form obtained by contraction on the three dual spaces. The product $\tens$ groups corresponding sites; direct sums use simultaneous blocks at all three sites. A positive diagonal tensor is $\Delta(w)=\sum_i w_i e_i\otimes e_i\otimes e_i$ with every $w_i\in\N$. A zero site matrix sends every tensor to zero. A zero source cannot reach a nonzero target, since $D>0$ and $K\ne0$.

\begin{lem}[Conversion calculus]\label{lem:calculus}
Identity conversion is feasible at denominator $1$. Feasible denominators are closed under positive multiples. If $X\ar{D}Y$ and $Y\ar{E}Z$, then $X\ar{DE}Z$. Tensoring conversions also multiplies their denominators. Finally, if $U,V$ are nonzero and
\begin{equation}\label{eq:catalytic-cancellation}
X\tens U\ar{D}Y\tens V,\qquad V\ar{E}U,
\end{equation}
then $X\ar{DE}Y$. Separate integral changes of basis at the three sites preserve the entire denominator spectrum.
\end{lem}
\begin{proof}
For identity conversion use a scalar catalyst and identity matrices. To replace $D$ by $qD$, multiply each of the three matrices by $q$. For composition, borrow the product of the two catalysts, apply the first conversion while leaving the second catalyst fixed, and then apply the second. Integral permutations of the grouped indices return the product in its original order. The scale is $D^3E^3=(DE)^3$. For a product of conversions use the three Kronecker products of their site matrices. For \eqref{eq:catalytic-cancellation}, borrow $U$ together with both catalysts. Apply the first conversion and then convert its $V$ factor back to $U$. The borrowed tensor is nonzero because it is a product of nonzero tensors over $\Z$. Integral changes of basis have integral inverses, so they can be composed on either end at denominator $1$.
\end{proof}

In particular, whenever the relevant spectra are nonempty,
\begin{equation}\label{eq:distance-triangle}
\Dmin(X,Z)\le\Dmin(X,Y)\Dmin(Y,Z),\qquad
\distc(X,Z)\le\distc(X,Y)+\distc(Y,Z).
\end{equation}
The same directed triangle convention applies with $+\infty$ allowed. There is no symmetry or separation axiom.

\begin{exam}[Distinct tensors at zero cost]\label{exam:zero-cost}
The tensors $\Delta(2,3)$ and $\Delta(3,2)$ differ in the given basis. Simultaneously exchanging the two coordinates at all three sites takes either tensor to the other at denominator $1$. Their two directed costs are zero. Thus a treatment of finite pseudometrics must not infer equality of tensors from zero cost.
\end{exam}

For the finite constructions in Sections~\ref{sec:geo-directed} and~\ref{sec:geo-spectrum}
we work over $\Q$. Let $U_i(T)$ be the image of the $i$th flattening,
spanned by the columns obtained by fixing the other two indices. Write
$p_i^{[i]}$ for action at site $i$. Call $L$ a \emph{selected summand} of
$T$, written $L\preceq T$, if there are three rational square matrices
$p_i$ such that
\begin{equation}\label{eq:selection}
 p_i^{[i]}T=L=p_i^{[i]}L\qquad (i=1,2,3).
\end{equation}
The matrices need only act as projections on the effective supports.
Related common actions occur in \cite{centers2023,liuliu2026}.

\begin{lem}[Selected summands and transport]\label{lem:common-projections}
There are finitely many $L\preceq T$, including $0$ and $T$.
If $L\preceq T$ and $L\ne T$, then $\dim U_1(L)<\dim U_1(T)$.
Suppose $F=F_1\otimes F_2\otimes F_3$ satisfies $FT=T'$ with
$U_i(T')=U_i(T)$ for all three sites. For every nonzero $L\preceq T$,
the tensor $FL$ is a nonzero selected summand of $T'$ and
$\dim U_2(FL)=\dim U_2(L)$.
\end{lem}
\begin{proof}
Zero and identity matrices give the two stated summands.
Using a site other than $i$ in \eqref{eq:selection} gives
$U_i(L)\subseteq U_i(T)$. Since $p_1$ fixes $U_1(L)$ pointwise,
equality at the first site would force $p_1^{[1]}T=T$, hence $L=T$.

If there is a summand $L$ other than $0,T$, then $T-L$ is selected by
$1-p_i$. Let $H\preceq T$ be selected by $q_i$. For $i\ne j$,
$q_i^{[i]}L=p_j^{[j]}H$ by commutation at different sites.
Given any two choices of $i$, take $j$ distinct from both. Thus the
left side has a common value $J$. Each $q_i^{[i]}$ fixes $J$ by the
right side, so $J\preceq L$ and, by subtraction, $H-J\preceq T-L$.
Both $L$ and $T-L$ have smaller first rank. Induction gives only
finitely many possible sums $J+(H-J)$.

For transport, $U_i(T')\subseteq F_i U_i(T)$. The support equalities
make the restrictions invertible. Extend their inverses to linear maps
$G_i$ on the ambient spaces. They undo the action also on $L$, by
$U_i(L)\subseteq U_i(T)$. Hence $FL\ne0$, and $F_i p_iG_i$ select $FL$
from $T'$. A site action cannot increase the second flattening rank.
Applying this bound to the action and its inverse on $FL$ gives equality.
\end{proof}

\begin{lem}[Descent of algebraic-integer matrices]\label{lem:integral-descent}
Suppose $X,Y$ are integer tensors of the same format and $h\in\N$. If three matrices with algebraic-integer entries satisfy $(L_1\otimes L_2\otimes L_3)X=hY$, then an integral catalytic witness at scale $h$ exists.
\end{lem}
\begin{proof}
The finitely many entries lie in a number field. Let $R$ be the subring they generate over $\Z$. It contains $1$ and is a finite free $\Z$-module: monic equations bound the powers of each generator needed to span it, and a subgroup of a characteristic-zero field is torsion-free. Choose a basis and let $K$ be the multiplication tensor of $R$ in that basis. Then $K\ne0$ since $1\cdot1=1$.

Write $M(a)$ for the integer matrix of multiplication by $a\in R$. In $L_1,L_2$ replace every scalar entry $a$ by the block $M(a)^{\rm T}$; in $L_3$ replace it by $M(a)$. These give three integer square matrices of the required enlarged sizes. For scalars $a,b,c\in R$, the resulting operation on $K$ represents
\begin{equation}\label{eq:regular-representation}
(x,y)\longmapsto c\bigl((ax)(by)\bigr)=(abc)(xy).
\end{equation}
Expanding the original tensor identity entry by entry now gives $h(Y\tens K)$ exactly. The same basis of the same multiplication tensor occurs on both sides. No division is used in the enlarged integer matrices.
\end{proof}

\section{Discriminant divisibility for quadratic multiplication}
\label{sec:quadratic}

For $m\in\Z_{\ge0}$, let $X_m$ be the coefficient tensor of multiplication
in $A_m=\Z[u]/(u^2-u-m)$, in the ordered basis $(1,u)$. Write $s=4m+1$.
The algebra $A_m\otimes\Q$ may be split; no nonsquare assumption on $s$
will be made.

\begin{thm}[Quadratic discriminant divisibility]\label{thm:quadratic}
Let $m,n\in\Z_{\ge0}$, $s=4m+1$, $t=4n+1$, and $D\in\N$. Then
\begin{equation}\label{eq:quad-main}
 X_m\longrightarrow_D^{\mathrm{cat}}X_n
 \quad\Longleftrightarrow\quad s\mid D^3t\quad\text{and}\quad t\mid D^6s.
\end{equation}
The catalyst in the necessity assertion is an arbitrary finite nonzero integer
tensor, and the three site matrices may be singular on the ambient spaces.
\end{thm}

\begin{proof}
We prove the integral-scale statement with $h\in\N$ in place of $D^3$:
\begin{equation}\label{eq:quad-integral-scale}
 \begin{gathered}
 \exists K\ne0,F_1,F_2,F_3\text{ integral}:\quad
 (F_1\otimes F_2\otimes F_3)(X_m\tens K)=h(X_n\tens K)\\
 \Longleftrightarrow\quad s\mid ht\quad\text{and}\quad t\mid h^2s.
 \end{gathered}
\end{equation}
Here the matrices have the square sizes prescribed by the tensor equation.

\emph{Splitting matrices.}
Write $X\xrightarrow{d}Y$ for a catalytic witness at positive
integer \emph{scale} $d$, so the right side is $d(Y\tens K)$.
Let $U_I=\sum_{i\in I}e_i^{\otimes 3}$, initially with $I=\{0,1\}$.
For $X=X_m$ put $\alpha=(1+\sqrt{s})/2$ and
$\Delta=2\alpha-1$. Thus $\alpha^2-\alpha=m$ and $\Delta^2=s$.
Consider the four algebraic-integer matrices
\begin{equation}\label{eq:frame-matrices}
 \begin{aligned}
 P&=\begin{pmatrix}1&-1\\\alpha&\alpha-1\end{pmatrix},&
 Q&=\begin{pmatrix}\alpha-1&\alpha\\1&-1\end{pmatrix},\\
 A&=\begin{pmatrix}\alpha-1&1\\\alpha&-1\end{pmatrix},&
 C&=\begin{pmatrix}1&\alpha\\1&1-\alpha\end{pmatrix}.
 \end{aligned}
\end{equation}
Using $\alpha^2=\alpha+m$ in each of the eight entries gives
\begin{equation}\label{eq:frame-actions}
 (P\otimes P\otimes Q)U_I=\Delta X,\qquad
 (A\otimes A\otimes C)X=sU_I.
\end{equation}
With $\rho=1$, $\kappa=0$, $\sigma=(1,-1)^{\rm T}$, and the all-ones
vector $\mathbf1$, their row and column sums satisfy
\begin{equation}\label{eq:frame-extraction}
 \begin{aligned}
 P\mathbf1&=\Delta e_\rho,& Q\mathbf1&=\Delta e_\kappa,\\
 A^{\rm T}\mathbf1&=\Delta e_\kappa,& C^{\rm T}\sigma&=\Delta e_\rho.
 \end{aligned}
\end{equation}
Fix the index $o=0$, so $\sigma_o=1$. We shall use the same identities
on taking tensor squares. Replace $I$ by $I\times I$, each matrix
and $\sigma$ by its Kronecker square, each distinguished index by the
corresponding pair, and $(X,s,\Delta)$ by
$(X^{\tens 2},s^2,\Delta^2)$. Both equations persist since
$U_{I\times I}=U_I\tens U_I$ and the sums factor.

In either format Lemma~\ref{lem:integral-descent} gives
$X\xrightarrow{s}U_I$. If $s\mid d^2$, then $d/\Delta$ is an
algebraic integer since its square is integral. Replacing $Q$ by
$(d/\Delta)Q$ gives $U_I\xrightarrow{d}X$.
We next prove the two obstructions $s\mid d$ for $X\xrightarrow{d}U_I$
and $s\mid d^2$ for $U_I\xrightarrow{d}X$. Their different exponents
come from two choices of contraction values of the same catalyst.

\emph{Pure covectors.}
For this argument use a real trilinear form $f$ on three finite-dimensional
spaces of covectors. Call a function $e$ a \emph{part} of $f$ if for each
$x$ there is $x'$ with $f(x',y,z)=e(x,y,z)=e(x',y,z)$ for every
$y,z$, and likewise after either cyclic permutation. Selecting in a different
variable shows that $e$ is linear in each variable and that equal
$f$-slices give equal $e$-slices. Call $x$ \emph{pure} if for each part
$e$ its entire slice $e(x,-,-)$ is either zero or $f(x,-,-)$.
A pure triple consists of three pure covectors with nonzero contraction.

Every $x$ is a finite sum of pure covectors. Indeed, let
$N_x=\{y:f(x,y,z)=0\text{ for all }z\}$. If $x$ is not pure, take a
part $e$ for which the slices of $e$ and $f-e$ at $x$ are both nonzero.
Choose $a=x'$ as above and set $b=x-a$. Selection in the third
variable gives $N_x\subseteq N_a\cap N_b$. If $y'$ represents the
selection of $y$ in the second variable, the two defining equalities
give $y-y'\in N_a$ and $y'\in N_b$. Choosing $y,z$ with
$(f-e)(x,y,z)\ne0$ gives $y-y'\notin N_x$. Choosing them with
$e(x,y,z)\ne0$ gives $y'\notin N_x$. Thus both inclusions are strict,
and induction on the codimension of $N_x$ proves the assertion.
Starting from a nonzero value and retaining a nonzero term at each of
the three sites now gives a pure triple whenever $f\ne0$.
At fixed $x,y,z$ the values $e(x,y,z)$ form a finite set, since each
pure term of $x$ contributes either zero or its full value.

Suppose linear substitutions satisfy
$f(Lx,My,Nz)=\gamma f(x,y,z)$ with $\gamma\ne0$.
For the slice map $H:x\mapsto f(x,-,-)$, one has
$\ker(HL)\subseteq\ker H$ and $\operatorname{im}(HL)\subseteq
\operatorname{im} H$. Rank-nullity forces equality in both.
Thus $L$ is invertible modulo the first annihilator, and likewise at
the other sites. It follows that $\gamma^{-1}e(L-,M-,N-)$ is a part.
Indeed, select a representative for $Lx$ and pull its slice back by
$L$, and do the same at the other sites. Surjectivity on slices then
shows that substitutions preserve purity. Applying the same reasoning
to the inverse substitutions on slices gives, for every part $e$,
a part $E$ with $E(Lx,My,Nz)=\gamma e(x,y,z)$. The values are
independent of the representatives because parts agree on equal
$f$-slices. No ambient inverse has been used.

\emph{Diagonal blocks and value groups.}
For either proposed conversion fix any witness with catalyst $K$.
Its real trilinear form $g$ is nonzero, as coordinate covectors read
off its entries. The form for $U_I\tens K$ is
\begin{equation}\label{eq:block-form}
 B(x,y,z)=\sum_{i\in I}g(x_i,y_i,z_i).
\end{equation}
Write $\iota_i u$ for $u$ placed in block $i$, with zeros elsewhere.
Every part $E$ of $B$ is a sum of parts $e_i$ of $g$ evaluated in
their respective blocks. Indeed, when two arguments occupy distinct
blocks, selection in the remaining variable gives zero. Restriction to
one block gives a part by taking that component of each representative.
Conversely, one may select representatives block by block. In particular
one can place a part or a pure triple in a single block.

For a pure triple $(x,y,z)$ of $B$, choose $i$ with $g(x_i,y_i,z_i)\ne0$.
The part supported on that block and equal to $g$ there must agree
with the full slice at each of $x,y,z$. Testing against constant
arguments at the other two sites shows that $\sum_j x_j$ and $x_i$
have equal $g$-slices, and similarly at the other sites. It follows that $g(\sum_j x_j,\sum_j y_j,\sum_j z_j)=B(x,y,z)$.
Testing instead with the same part of $g$ in every block shows that
each sum is pure for $g$. Consequently if the sums are
$\Delta u',\Delta v',\Delta w'$, the triple $(u',v',w')$ is pure
and its value times $\Delta^3$ is $B(x,y,z)$.

Fix one pure triple $(u_0,v_0,w_0)$ of $g$. At the first site allow
all covectors whose coordinates belong to the $\Z$-span of the
coordinates of $u_0$, and use $v_0,w_0$ at the other sites.
Let $\mathcal B$ be the product of the three resulting modules,
$\mathcal P$ its set of pure triples, and $\mathcal E$ the parts of $g$.
Define two additive subgroups of $\R$ by
\begin{equation}\label{eq:value-groups}
 M_+=\langle g(u,v,w):(u,v,w)\in\mathcal P\rangle_{\Z},\qquad
 M_-=\langle e(u,v,w):e\in\mathcal E,\ (u,v,w)\in\mathcal B\rangle_{\Z}.
\end{equation}
Both contain $g(u_0,v_0,w_0)\ne0$. Each coordinate module has a finite
generating set obtained by placing the allowed scalar generators on
individual axes. At the finitely many triples of generators, all parts
together take only finitely many values. Trilinearity gives finite
generation of $M_-$, and $M_+\subseteq M_-$ since $g$ is a part.
A subgroup of a finitely generated abelian group is finitely generated.

If multiplication by a real number $r$ preserves either group, $r$ is
an algebraic integer. Indeed, the group is free of finite positive
rank over $\Z$. By Cayley--Hamilton the monic characteristic polynomial of
multiplication by $r$ annihilates the group. Evaluating on a nonzero
element shows that the polynomial vanishes at $r$.

\emph{From $X$ to $U_I$.}
Let $F_i$ be the three witness matrices at scale $d$.
On covectors, \eqref{eq:frame-actions} and the witness give a substitution
of $B$ into itself with multiplier $\Delta d$. The three maps are
$P^{\rm T}F_1^{\rm T}$, $P^{\rm T}F_2^{\rm T}$ and $Q^{\rm T}F_3^{\rm T}$.
Here and below the splitting matrices act only on the block index.
The $F_i$ may mix all coordinates. Place $(u,v,w)\in\mathcal P$ in
block $o$ and apply these substitutions. The triple remains pure.
By \eqref{eq:frame-extraction} the sums of its blocks are
$\Delta u',\Delta v',\Delta w'$, where $u',v',w'$ are the blocks
$\rho,\rho,\kappa$ of $F_1^{\rm T}\iota_o u,F_2^{\rm T}\iota_o v,
F_3^{\rm T}\iota_o w$, respectively. These blocks are in the
prescribed modules by integrality. Recovering the pure triple gives
\begin{equation}\label{eq:forward-stable}
 \Delta^3g(u',v',w')=\Delta d\,g(u,v,w),\qquad
 (d/s)M_+\subseteq M_+.
\end{equation}
The rational algebraic integer $d/s$ is an integer, so $s\mid d$.

\emph{From $U_I$ to $X$.}
The substitutions are now $F_1^{\rm T}A^{\rm T}$,
$F_2^{\rm T}A^{\rm T}$ and $F_3^{\rm T}C^{\rm T}$, with multiplier $ds$.
For a generator $e(u,v,w)$ of $M_-$, place $e$ in block $o$ and
transport this part forward to a part $E$ of $B$ as above.
Test the transport identity on the block vectors
$(u)_i,(v)_i,(\sigma_i w)_i$. The original part gives $e(u,v,w)$
since $\sigma_o=1$. By \eqref{eq:frame-extraction} the substituted
vectors are $\Delta x',\Delta y',\Delta z'$, where
$x'=F_1^{\rm T}\iota_\kappa u$, $y'=F_2^{\rm T}\iota_\kappa v$ and
$z'=F_3^{\rm T}\iota_\rho w$.
Every block belongs to its prescribed module. Expanding $E$ gives
\begin{equation}\label{eq:reverse-stable}
 \begin{aligned}
 \Delta^3 E(x',y',z')&=ds\,e(u,v,w),\\
 (d/\Delta)e(u,v,w)&=\sum_i e_i(x'_i,y'_i,z'_i)\in M_- .
 \end{aligned}
\end{equation}
Thus $d/\Delta$ preserves $M_-$. Its square $d^2/s$ is a rational
algebraic integer, proving $s\mid d^2$.

\emph{Between two orders.}
Scales multiply under products and composition. For composition through
a nonzero intermediate tensor one may borrow it together with the two
catalysts, apply the two witnesses in parallel and exchange the two
output factors, returning the borrowed tensor.
Composing $X_m\xrightarrow{h}X_n$ with $X_n\xrightarrow{t}U_I$
gives $s\mid ht$. For the other direction the squared splitting data
for $X_m$ allow scale $s$ since $s^2\mid s^2$. Composing with the
tensor square of the given witness and applying the reverse obstruction
to $X_n^{\tens 2}$ gives
\begin{equation}\label{eq:frame-chain}
 U_I^{\tens 2}\xrightarrow{s} X_m^{\tens 2}
          \xrightarrow{h^2} X_n^{\tens 2},\qquad
 t^2\mid (sh^2)^2.
\end{equation}
Hence $t\mid sh^2$. Using a single copy at scale $s$ in the first
step would have given only $t\mid s^2h^2$. The square here derives a
necessary condition on the given one-copy witness.

\emph{Sufficiency.}
Put $g=\gcd(s,t)$, $S=s/g$, and $T=t/g$. The two divisibilities become
$S\mid h$ and $T\mid h^2$. Write $h=S q$. Since $(S,T)=1$, we have
$T\mid q^2$. Choose
\begin{equation}\label{eq:quad-algebraic-entries}
 a=\sqrt S,\qquad b=\sqrt T,\qquad u=(a-b)/2,\qquad r=q/b.
\end{equation}
The elements $a,b,r$ are algebraic integers, since their squares are
$S,T,q^2/T\in\Z$. For the half-difference put $c=nS-mT$. The identity
$sT=tS$ gives
\begin{equation}\label{eq:quad-half-integral}
 u^2-au=(T-S)/4=c,\qquad u^4-(S+2c)u^2+c^2=0.
\end{equation}
The monic quartic proves that $u$ is integral. In particular this argument
also covers reduced discriminants $S,T$ both congruent to $3$ modulo $4$.

In coefficient-action convention take
\begin{equation}\label{eq:quad-matrices}
 L_1=L_2=\begin{pmatrix}a&0\\u&b\end{pmatrix},\qquad
 L_3=r\begin{pmatrix}b&-u\\0&a\end{pmatrix}.
\end{equation}
A direct bilinear substitution gives
\begin{equation}\label{eq:quad-matrix-identity}
 (L_1\otimes L_2\otimes L_3)X_m=a^2br X_n=hX_n.
\end{equation}
Indeed the input substitutions are $(a x_0+u x_1,bx_1)$ and
$(a y_0+u y_1,by_1)$. The output map cancels the cross terms in its first
coordinate; the remaining identities are $2u+b=a$ and
$m b^2-u^2-u b=n a^2$, the latter equivalent to $sT=tS$.

For completeness, the integer matrices supplied by
Lemma~\ref{lem:integral-descent} can be read directly from
\eqref{eq:quad-matrices}. Choose an integral basis of the order generated
by their entries, and write $M(z)$ for multiplication by $z$ in that basis.
The first two integer block matrices replace each entry $z$ by
$M(z)^{\rm T}$; the third replaces it by $M(z)$. Borrow the multiplication
tensor of this order. Its associativity and commutativity turn
\eqref{eq:quad-matrix-identity} into the required integer tensor equation,
with that same nonzero multiplication tensor returned in its original
basis. This proves sufficiency in~\eqref{eq:quad-integral-scale}.
Finally substitute $h=D^3$.
\end{proof}

For $k\in\N$ and $N\in\N$, define the ceiling root in the divisibility order by
\begin{equation}\label{eq:quad-ceiling-root}
 \rho_k(N)=\prod_{p\mid N}p^{\lceil v_p(N)/k\rceil}.
\end{equation}
Thus $N\mid D^k$ if and only if $\rho_k(N)\mid D$. This operation is
different from the ordinary ceiling of the real $k$th root.

\begin{cor}[The entire denominator spectrum]\label{cor:minimum}
With the notation of Theorem~\ref{thm:quadratic}, put
$g=\gcd(s,t)$, $S=s/g$, and $T=t/g$. Then
\begin{equation}\label{eq:quad-minimum}
 M(m,n)=\operatorname{lcm}\bigl(\rho_3(S),\rho_6(T)\bigr),\qquad
 \allD(X_m,X_n)=M(m,n)\N.
\end{equation}
In particular $M(m,n)$ is the least feasible positive denominator.
\end{cor}
\begin{proof}
Cancel $g$ in~\eqref{eq:quad-main}, use $(S,T)=1$, and apply
\eqref{eq:quad-ceiling-root}. Both ceiling roots must divide $D$, which is
equivalent to their least common multiple dividing $D$.
\end{proof}

\begin{cor}[Primewise minimum and directed cost]\label{cor:valuations}
For $a_p=v_p(s)$ and $b_p=v_p(t)$, define
\begin{equation}\label{eq:quad-exponent}
 e_p(m,n)=
 \begin{cases}
  \lceil(a_p-b_p)/3\rceil,&a_p\ge b_p,\\
  \lceil(b_p-a_p)/6\rceil,&a_p<b_p.
 \end{cases}
\end{equation}
Then
\begin{equation}\label{eq:quad-cost}
 M(m,n)=\prod_p p^{e_p(m,n)},\qquad
 \distc(X_m,X_n)=\sum_p e_p(m,n)\log_2p.
\end{equation}
\end{cor}
\begin{proof}
The two valuation inequalities in~\eqref{eq:quad-main} are
$a_p\le3v_p(D)+b_p$ and $b_p\le6v_p(D)+a_p$. Their least simultaneous
nonnegative integral solution is~\eqref{eq:quad-exponent}. Taking logarithms
of the finite product proves the cost formula.
\end{proof}

\begin{rem}\label{rem:quad-boundaries}
The full multiplicities of shared prime factors are cancelled before
rounding in~\eqref{eq:quad-exponent}. For instance $s=3^8$, $t=3^4$ leave $S=3^4$, $T=1$,
with least denominators $9$ and $3$ in the two directions.
For $s=21$, $t=33$ the reduced pair is $(7,11)$, both $3$ modulo $4$.
Since $s,t$ are odd, $e_2(m,n)=0$.
The half-difference argument~\eqref{eq:quad-half-integral} proves that no
extra denominator at two is needed for sufficiency. When $m=0$, evaluation
at the roots $0,1$ is unimodular, so $X_0$ is integrally equivalent to the
two-term diagonal tensor. Perfect-square discriminants are also included:
the algebra then splits over $\Q$, but its integral order can still have
nontrivial conversion cost. At $D=1$ the two divisibilities reduce to $s\mid t$ and $t\mid s$,
so $M(m,n)=1$ holds precisely when $m=n$.
This separation property is specific to this quadratic family; it is not
required of the universal pseudometric realizations below.
\end{rem}

\begin{exam}[Unequal costs in the two directions]\label{exam:quad-asymmetry}
Take $m=20$ and $n=156$, so $s=81=3^4$ and $t=625=5^4$. Then
\begin{equation}\label{eq:quad-asymmetry}
 M(20,156)=3^2\cdot5=45,\qquad
 M(156,20)=3\cdot5^2=75.
\end{equation}
The two costs are $\log_2 45$ and $\log_2 75$. Already the pair with
discriminants $81$ and $1$ has minimum denominators $9$ and $3$.
\end{exam}

The proof of Theorem~\ref{thm:quadratic} applies directly to an arbitrary
catalyst and does not use a mixed-direction product formula. The Boolean
products considered in the next section will be treated under their own
squarefreeness and coprimality hypotheses.

\section{Quadratic Hamming costs and the \texorpdfstring{$L_1$}{L1} closure}\label{sec:hamming}

Let $Q_i$ be the multiplication tensor of
$\mathbb Z[u]/(u^2-u-m_i)$, where $m_i\in\NN$ and $s_i=4m_i+1$ is the discriminant.
Let $U$ be the diagonal tensor of length two with both coefficients one.
The multiplication tensor at $m=0$ is integrally equivalent to $U$:
the map $(a,b)\mapsto(a,a+b)$ identifies
$\mathbb Z[u]/(u^2-u)$ with $\mathbb Z\times\mathbb Z$ and has
determinant one. This equivalence and its inverse have denominator one.
For $x\in\{0,1\}^r$, define
\begin{equation}\label{geo:eq-cube}
 T_x=\mathop{\tens}_{i=1}^r B_i(x_i),\qquad
 B_i(0)=U,\quad B_i(1)=Q_i.
\end{equation}
The empty product is the scalar tensor one.

\begin{thm}[Exact weighted Hamming spectrum]\label{thm:hamming}
Assume that the $s_i$ are squarefree and pairwise coprime. Then
\begin{equation}\label{geo:eq-hamming-spectrum}
 \mathcal D(T_x,T_y)=
 \left(\prod_{i:x_i\ne y_i}s_i\right)\mathbb Z_{>0},
 \qquad
 \distc(T_x,T_y)=\sum_{i=1}^r|x_i-y_i|\log_2s_i.
\end{equation}
In particular these costs are symmetric, although the cost for the
general quadratic family need not be symmetric.
\end{thm}
\begin{proof}
The quadratic divisibility theorem, applied to discriminants $s_i$ and
$1$, says that a change in either direction in coordinate $i$ has
precisely the positive multiples of $s_i$ as denominators. Here
squarefreeness turns both $s_i\mid D^3$ and $s_i\mid D^6$ into
$s_i\mid D$. The product calculus gives the upper bound in
\eqref{geo:eq-hamming-spectrum}.

For the lower bound induct on the word length, beginning with the
empty product. Split off the first coordinate $i$. Put $b_i=s_i$ if
it changes and $b_i=1$ otherwise. By the upper bound the remaining
coordinates admit their reverse conversion at denominator
\begin{equation}\label{geo:eq-complement}
 E_i=\prod_{j\ne i:x_j\ne y_j}s_j.
\end{equation}
If $D$ is feasible, cancellation in Lemma~\ref{lem:calculus} gives
$b_i\mid DE_i$. Exchanging the two factors and cancelling the first
coordinate by its reverse conversion leaves a conversion of the
remaining word at denominator $Db_i$. Induction gives $E_i\mid Db_i$.
Since $(b_i,E_i)=1$, both divide $D$ and so does their product.
Taking logarithms proves the distance formula.
\end{proof}

\begin{rem}\label{geo:rem-mixed}
The distance vanishes exactly when the words agree at every coordinate
with $m_i>0$. A coordinate with $s_i=1$ contributes zero and can be
dropped when forming the family of cost matrices in the next subsection.
The proof includes both directions of change in different coordinates,
but uses pairwise coprime squarefree discriminants. It is not an
extension of a same-direction product formula to arbitrary mixed
products. In particular, equality of products of discriminants is not
asserted to imply denominator-one conversion.
\end{rem}

\subsection{The scaled closure of the quadratic family}
\label{sec:geo-cut}

For a finite label set $V$ and a cut $b:V\to\{0,1\}$, put
\begin{equation}\label{geo:eq-cut}
 c_b(x,y)=|b(x)-b(y)|.
\end{equation}
The finite cut cone consists of all nonnegative linear combinations of
these matrices. We use the finite-coordinate description of a finite
$L_1$ pseudometric, namely $d(x,y)=\sum_j|f_j(x)-f_j(y)|$ for a finite
list of real functions. The classical equivalence with distances on
finite subsets of general $L_1$ spaces is given in
\cite[Theorem~4.2.6]{dezaLaurent1997}, allowing repeated points.
To see the cut description directly, sort the distinct values of each
$f_j$. Every gap between consecutive values contributes its length
times the cut separating the values below and above the gap.
Conversely, $x\mapsto(w_j b_j(x))_j$ realizes $\sum_j w_j c_{b_j}$
in finite-dimensional $\ell_1$ for $w_j\ge0$.

\begin{lem}[Disjoint arithmetic weights]\label{lem:arithmetic-weights}
For every integer $a\ge0$ there is a squarefree integer $s(a)>1$, congruent
to one modulo four, such that
\begin{equation}\label{geo:eq-weight-window}
 6a+2\le\log_2s(a)\le6a+8.
\end{equation}
The integers can be chosen so that $s(a)$ and $s(a')$ are coprime
whenever $a\ne a'$.
\end{lem}
\begin{proof}
Put $N_a=2^{3a+1}$. Three applications of Bertrand's postulate \cite{erdos1932} supply
one prime in each of $(N_a,2N_a]$, $(2N_a,4N_a]$, and
$(4N_a,8N_a]$. All three are odd. Two have the same residue modulo
four; take their product for $s(a)$. It is squarefree and congruent
to one modulo four, and lies between $N_a^2$ and $(8N_a)^2$.
Every prime divisor lies in $(N_a,N_{a+1}]$, so different values of
$a$ use disjoint sets of primes.
\end{proof}

\begin{thm}[Scaled $L_1$ closure]\label{thm:l1}
On any fixed finite label set take the cost matrices in
Theorem~\ref{thm:hamming}, omitting zero-weight coordinates and
allowing the empty product. The closure under one common positive
rescaling per matrix and passage to limits is exactly the finite
$L_1$ pseudometric cone.
\end{thm}
\begin{proof}
We give an explicit approximation. If
\begin{equation}\label{geo:eq-target-cuts}
 d_0=\sum_{j=0}^{r-1}w_jc_{b_j},\qquad w_j\ge0,
\end{equation}
then for every $T>0$ there is such a rescaled cost $a_T$ satisfying
\begin{equation}\label{geo:eq-cut-error}
 d_0(x,y)\le a_T(x,y)\le d_0(x,y)+3r/T
 \quad(x,y\in V).
\end{equation}
If zero weights are removed from \eqref{geo:eq-target-cuts}, all zero
entries of $d_0$ will be preserved exactly by the approximants.

Let $q_j=\lceil Tw_j\rceil$, $a_j=(r+1)q_j+j$, and
\begin{equation}\label{geo:eq-common-scale}
 \lambda_T=\frac1{6(r+1)T}.
\end{equation}
The integers $a_j$ are distinct: their residues modulo $r+1$ are the
distinct indices $j$. Choose $s_j=s(a_j)$ from
Lemma~\ref{lem:arithmetic-weights} and put $m_j=(s_j-1)/4$. These are
positive integers and the $s_j$ satisfy the hypotheses of
Theorem~\ref{thm:hamming}. Its cost for the binary word
$(b_j(x))_j$ at label $x$, multiplied by $\lambda_T$, is
\begin{equation}\label{geo:eq-approximating-cuts}
 a_T(x,y)=\sum_j\lambda_T\log_2s_j\,c_{b_j}(x,y).
\end{equation}
The inequalities $Tw_j\le q_j<Tw_j+1$ and
\eqref{geo:eq-weight-window} give
\begin{equation}\label{geo:eq-one-weight-error}
 w_j\le\lambda_T\log_2s_j\le w_j+3/T.
\end{equation}
Summing proves \eqref{geo:eq-cut-error}. If every retained weight is
positive and $d_0(x,y)=0$, every retained cut has equal values at $x,y$;
then \eqref{geo:eq-approximating-cuts} vanishes too. The zero matrix is
realized by the empty product.

Every approximant lies in the cut cone. To check closedness, write
$\mu(d)=\sum_{x,y}|d(x,y)|$. Collect repeated cuts into one weight
per Boolean function and give constant cuts weight zero. Every
remaining weight is bounded by an entry it contributes to, hence by
$\mu(d)$. For a point $d$ in the closure take $R=\mu(d)+1$.
The cone lies in the union of two closed sets, the continuous image
of the compact weight box $[0,R]^{\{0,1\}^V}$ and the set of matrices
$e$ with $\mu(e)\ge R$. The second set excludes $d$, so $d$ belongs
to the first. This proves the reverse inclusion.
\end{proof}

\section{Every finite directed pseudometric}
\label{sec:geo-directed}

To prescribe least denominators, we use tensors of format
$n\times n\times n$.
Write $\Delta(w)=\sum_iw_ie_i\otimes e_i\otimes e_i$.

\begin{lem}[Marked diagonal minima]\label{lem:marked-minimum}
Let $V$ be nonempty and finite, and let
$\delta:V\times V\to\N$ satisfy
\begin{equation}\label{eq:marked-triangle}
 \delta(x,x)=1,\qquad
 \delta(x,z)\mid\delta(x,y)\delta(y,z).
\end{equation}
Choose
distinct primes $P_i>\max_{x,y}\delta(x,y)$ and set
\begin{equation}\label{geo:eq-marked}
 Y_x=\Delta\bigl(P_i\delta(x,i)^3\bigr)_{i\in V}.
\end{equation}
Then $\min\allD(Y_x,Y_y)=\delta(x,y)$. More precisely, for $D\in\N$,
\begin{equation}\label{geo:eq-marked-window}
 P_y\nmid D\quad\Longrightarrow\quad
 \bigl(D\in\allD(Y_x,Y_y)\ \Longleftrightarrow\ \delta(x,y)\mid D\bigr).
\end{equation}
\end{lem}
\begin{proof}
If $\delta(x,y)\mid D$, the divisibility triangle shows that the
diagonal first-site entries
$(D\delta(y,i)/\delta(x,i))^3$ are integers. They give a direct
witness, with the other two site matrices equal to the identity.

For necessity in \eqref{geo:eq-marked-window}, fix a witness with catalyst
$K$ and work over $\Q$. Take as states the nonzero selected summands
$L_z\preceq K$ of Lemma~\ref{lem:common-projections}.
This set is finite and contains $K$. Choose a positive integer $C$
clearing all their coefficient denominators in the original catalyst
bases, and write $c_z$ for the positive gcd of the coefficients of $CL_z$.

The tensor with sole block $P_i\delta(x,i)^3L_z$ at source label $i$
is a selected summand of $Y_x\tens K$. Use the three projections
selecting $L_z$ there and zero on all other labels. The supports of
$Y_x\tens K$ and $D^3(Y_y\tens K)$ agree at all three sites because all
diagonal weights are nonzero. The witness therefore takes the selected
summand to a nonzero selected summand of $D^3(Y_y\tens K)$.
To see where this image can have nonzero coefficients, write its
three outer labels in order. Its expression as a first-site action
forces the second and third labels to agree. Its expression as a
second-site action forces the first and third labels to agree.
Choose a nonzero output block at some label $j$. Restricting the three
projection equations and the three equations fixing the image to this
block gives the corresponding six equations on $K$, after cancelling
the nonzero weight $D^3P_j\delta(y,j)^3$. The block is therefore
$D^3P_j\delta(y,j)^3L_{z'}$ for some state $z'$.
This block is the image of $P_i\delta(x,i)^3L_z$ under the three
$(j,i)$ submatrices of the original integer witness. After multiplying
both blocks by $C$, each output coefficient is an integer linear
combination of the input coefficients. Thus for every $(i,z)$ the chosen
$(j,z')$ satisfies
\begin{equation}\label{geo:eq-marked-content}
 P_i\delta(x,i)^3c_z
 \mid D^3P_j\delta(y,j)^3c_{z'}.
\end{equation}
Take $i=y$. Choose $z$ maximizing $v_{P_y}(c_z)$, and among those
maximizers choose one maximizing $v_q(c_z)$, for an arbitrary prime
$q$. No entry of $\delta$ is divisible by $P_y$ and $P_y\nmid D$.
If $j\ne y$, the $P_y$-valuation in \eqref{geo:eq-marked-content}
would force $v_{P_y}(c_{z'})>v_{P_y}(c_z)$, a contradiction.
Thus $j=y$ and $z'$ is also a first maximizer. The $q$-valuation and
the tie-breaking choice give
\begin{equation}\label{geo:eq-marked-bound}
 v_q\bigl(P_y\delta(x,y)^3\bigr)
 \le v_q(D^3P_y),
\end{equation}
since $\delta(y,y)=1$. Cancelling $P_y$ and comparing every prime
shows $\delta(x,y)\mid D$.
In particular no positive $D<\delta(x,y)<P_y$ is feasible. The direct
witness at $D=\delta(x,y)$ attains this bound. For a related diagonal
transition argument, see \cite[Lemma~3.1]{liuliu2026spectra}.
\end{proof}

\begin{thm}[All integer directed pseudometrics]\label{thm:integer-directed}
Let $V$ be a nonempty finite set of cardinality $n$, and let
$d_0:V\times V\to\Z_{\ge0}$ have zero diagonal and
satisfy the directed triangle inequality. There are nonzero positive
diagonal integer tensors $Y_x$ of format $n\times n\times n$ such
that
\begin{equation}\label{geo:eq-integer-realization}
 \min\allD(Y_x,Y_y)=2^{d_0(x,y)},\qquad \distc(Y_x,Y_y)=d_0(x,y).
\end{equation}
Distinct labels may have zero distance in either or both directions.
\end{thm}
\begin{proof}
Apply Lemma~\ref{lem:marked-minimum} to
$\delta(x,y)=2^{d_0(x,y)}$. Its divisibility triangle is exactly the
integer triangle inequality. The tensors are explicitly
\begin{equation}\label{geo:eq-integer-weights}
 Y_x=\Delta\bigl(P_i8^{d_0(x,i)}\bigr)_{i\in V},
 \qquad P_i>2^{\max d_0}.
\end{equation}
This proves the two equalities and includes zero entries without taking
a quotient.
\end{proof}

\begin{rem}\label{geo:rem-zero}
If $d_0(x,y)=0$ and $d_0(y,x)>0$, the first direction is already
possible by integer site matrices, while the other requires a
nontrivial denominator. Mutual zero distance is also allowed. It
means integral catalytic equivalence, not equality of tensor entries.
\end{rem}

\begin{thm}[Closure in fixed dimensions]\label{thm:real-directed}
Fix a finite label set of size $n\ge1$. The closure, in the space
of real $n\times n$ matrices, of all positive common rescalings
of finite directed cost matrices of positive diagonal integer
tensors of format $n\times n\times n$ is the cone of all finite
real directed pseudometrics. For every such $d_0$ and every
$\varepsilon>0$, an approximant can be chosen with
\begin{equation}\label{geo:eq-rounding-error}
 d_0(x,y)\le\varepsilon \distc(Y_x,Y_y)<d_0(x,y)+\varepsilon
 \quad(x,y\in V).
\end{equation}
All zero entries are preserved exactly.
\end{thm}
\begin{proof}
Set
\begin{equation}\label{geo:eq-rounding}
 m(x,y)=\left\lceil d_0(x,y)/\varepsilon\right\rceil.
\end{equation}
The ceiling is monotone and subadditive, so $m$ is an integer directed
pseudometric. It is zero exactly where $d_0$ is zero. Realize $m$
by Theorem~\ref{thm:integer-directed} and rescale its cost by the single
factor $\varepsilon$. The defining property of the ceiling gives
\eqref{geo:eq-rounding-error}.

Conversely, nonnegativity, the zero diagonal and all directed triangle
inequalities hold for each finite cost matrix by
Lemma~\ref{lem:calculus}. These finitely many closed linear
conditions are preserved by a common positive scale and by limits.
\end{proof}

\begin{rem}\label{geo:rem-symmetric}
For symmetric target matrices, the rounding in
\eqref{geo:eq-rounding} is symmetric. Thus taking the maximum or
the mean of the two directed costs has scaled closure equal to the
full symmetric pseudometric cone. Taking their sum gives the same
closure after dividing the common scale by two. For the reverse
inclusion, both a directed cost and its transpose satisfy the directed
triangle inequalities. Taking a pointwise maximum or a nonnegative
linear combination preserves them. The generalized metric framework is classical \cite{lawvere1973}; the assertion here is their realization by arithmetic
tensor conversion costs.
\end{rem}

\begin{exam}\label{geo:ex-five}
For the graph distance of $K_{3,2}$, choose markers $5,7,11,13,17$.
The five diagonal coefficient rows in \eqref{geo:eq-integer-weights}
are
\begin{equation}\label{geo:eq-five-rows}
 \begin{pmatrix}
 5&448&704&104&136\\
 320&7&704&104&136\\
 320&448&11&104&136\\
 40&56&88&13&1088\\
 40&56&88&832&17
 \end{pmatrix}.
\end{equation}
Their directed costs are exactly that symmetric graph distance.
The graph distance does not belong to the $L_1$ cone: the classical
pentagonal inequality bounds the sum of the four within-part distances
by the sum of the six cross-part distances, while these sums here are
$8$ and $6$. Thus the general diagonal realization reaches geometries
outside the restricted quadratic Hamming closure. Indeed, for a cut selecting $a$ vertices on the three-point side
and $b$ on the two-point side, the cross-part sum minus the within-part
sum is $(a-b)(a-b-1)\ge0$. This extends to the cut cone by linearity
\cite{dezaLaurent1997}.
\end{exam}

\section{Principal denominator spectra}
\label{sec:geo-spectrum}

A least denominator need not determine all feasible denominators.
The next result characterizes the positive tables that generate principal
spectra, with one common tensor format.

\begin{thm}[Classification of principal spectra]\label{thm:principal}
Let $V$ be a nonempty finite set and let
$\delta:V\times V\to\N$. There exist nonzero integer
tensors $X_x$ of one common format with
\begin{equation}\label{eq:principal-table}
 \allD(X_x,X_y)=\delta(x,y)\N\qquad(x,y\in V)
\end{equation}
if and only if
\begin{equation}\label{eq:principal-conditions}
 \delta(x,x)=1,\qquad
 \delta(x,z)\mid\delta(x,y)\delta(y,z)\qquad(x,y,z\in V).
\end{equation}
\end{thm}
\begin{proof}
The identity witness gives $\delta(x,x)\mid1$. Composition of witnesses
at denominators $\delta(x,y)$ and $\delta(y,z)$ gives the divisibility
triangle. Sufficiency follows from Theorem~\ref{thm:fixed-format} below.
\end{proof}

For $r>0$, put
\begin{equation}\label{eq:identity-block}
 J_r=e\otimes\sum_{a=1}^r f_a\otimes g_a,
\end{equation}
a tensor of format $1\times r\times r$.

\begin{lem}[Integral transition inequalities]\label{lem:rank-content-block}
Let $r_i,w_i,v_i\in\N$ for $1\le i\le n$, where $n\ge1$, and write
\begin{equation}\label{geo:eq-block-tensor}
 F_w=\bigoplus_{i=1}^n w_iJ_{r_i},\qquad w_i,v_i>0.
\end{equation}
If $F_w$ converts catalytically to $F_v$ at denominator $D>0$, there
is a finite nonempty state set $Z$, positive integers $u_z,c_z$, such that for every pair $(i,z)$ there is a pair $(j,z')$ satisfying
\begin{equation}\label{geo:eq-transition}
 r_i u_z=r_j u_{z'},\qquad
 w_i c_z\mid D^3v_jc_{z'}.
\end{equation}
\end{lem}
\begin{proof}
Fix a witness with catalyst $K$ and take rational coefficients. Among
the nonzero selected summands $L\preceq K$, let $Z$ index all tensors
$L_z$ of smallest first-site rank, and denote that rank by $h$.
The family of selected summands is finite by
Lemma~\ref{lem:common-projections}. It contains $K$ by the identity
projections, so $Z$ is finite and nonempty. Set $u_z=\dim U_2(L_z)$, which
is positive since $L_z\ne0$.

For a catalyst-format tensor $L$, let $B_i(L)$ be $J_{r_i}\tens L$
inserted at label $i$ with zero coefficients elsewhere. The witness
acts from $\sum_i w_iB_i(K)$ to $\sum_j D^3v_jB_j(K)$. Their three
supports agree, since changing a nonzero block weight rescales the
flattening columns of that block. The site maps restrict to
isomorphisms on these supports. Indeed, the target support at a site
is contained in the image of the source support there, and the two
supports have the same dimension.

For $(i,z)$, place the projections selecting $L_z$ on source label $i$,
using the same projection on each copy at the second and third sites
and zero on the other labels. They select $w_iB_i(L_z)$ and fix it.
By Lemma~\ref{lem:common-projections}, the witness sends it to a
nonzero selected summand $S$ of the target. The first-site rank of
$B_i(L)$ equals $\dim U_1(L)$ because its nonzero first-site flattening
columns lie in the copy of $U_1(L)$ at label $i$, and a single diagonal
copy supplies a spanning set. A nonzero block weight preserves this
rank. Since site actions cannot increase a flattening rank,
$\dim U_1(S)\le h$.

At the second and third sites index each copy by its label and its
copy number. In $S$, terms with unequal second and third copy indices
vanish by expressing $S$ as a first-site action on the target. When
the two copy indices agree, the first label must be their label by
expressing $S$ as a second-site action. At the supported indices,
the same first-site matrix block acts on $K$ in every copy of a label.
Consequently $S$ is a sum of terms $D^3v_jB_j(H_j)$. At any copy of
label $j$, reading the three projection equations and the three
equations fixing $S$ gives the corresponding six equations on $K$ and
$H_j$, after cancelling $D^3v_j$. These equations use the diagonal
matrix block at label $j$ on the first site and those at the chosen copy
on the other two sites. In particular, $H_j\preceq K$ for every $j$.

Pick $j$ with $H_j\ne0$. The coordinate projections to label $j$ and its
copies select $D^3v_jB_j(H_j)$ from $S$. If it differed from $S$, its
first-site rank would be strictly smaller than $\dim U_1(S)$ by
Lemma~\ref{lem:common-projections}. Its rank is $\dim U_1(H_j)\ge h$,
which would contradict $\dim U_1(S)\le h$. Hence $S$ equals this block, and $H_j=L_{z'}$
for some $z'\in Z$. Lemma~\ref{lem:common-projections} also gives
preservation of the second-site rank under this transport. The second
support of $B_i(L_z)$ is the direct sum of $r_i$ copies of $U_2(L_z)$, one for
each fixed diagonal copy in the third index. The same description
at the target gives the rank equality in \eqref{geo:eq-transition}.

Choose a single positive integer $C$ clearing the coefficients of all
the $L_z$ in the original ambient coordinates of $K$, and let $c_z$ be
the positive gcd of the coefficients of $CL_z$. The original integer
site matrices take $Cw_iB_i(L_z)$ exactly to $CD^3v_jB_j(L_{z'})$.
Each output coefficient is an integer linear combination of input
coefficients. The nonempty identity blocks repeat the coefficients
and add zeros, so the two gcds are $w_ic_z$ and $D^3v_jc_{z'}$.
This proves the divisibility in \eqref{geo:eq-transition}.
\end{proof}

\begin{prop}[Squarefree dimension labels]
\label{prop:squarefree-labels}
Let $r_1,\ldots,r_n$ be distinct positive squarefree integers.
For every two positive weight vectors $w,v$ and every $D>0$,
\begin{equation}\label{geo:eq-block-criterion}
 D\in\allD(F_w,F_v)
 \quad\Longleftrightarrow\quad
 w_i\mid D^3v_i\quad(1\le i\le n).
\end{equation}
The forward implication allows every finite nonzero integer catalyst.
The reverse implication needs only the scalar catalyst.
\end{prop}
\begin{proof}
The reverse direction uses on the first site the diagonal matrix with
entries $D^3v_i/w_i$ and uses identities on the other sites.

For the forward direction fix $i$ and an arbitrary prime $q$.
Set $N=\max_j r_j$. For a positive integer $a$, write $f_a(p)$ for
its prime exponent at $p$ when $p$ is prime, and put $f_a(p)=0$
at the other nonnegative integers. Define the additive score by
\begin{equation}\label{geo:eq-score}
 s_i(a)=\sum_{p=0}^N\epsilon_i(p)f_a(p),\qquad
 \epsilon_i(p)=\begin{cases}1,&f_{r_i}(p)>0,\\-1,&f_{r_i}(p)=0.\end{cases}
\end{equation}
Prime exponents add under multiplication, so the score sends a
product of positive integers to the sum of their scores.
For each $p$, the exponent vectors of the labels have entries $0$ or
$1$. The choice of sign makes the summand for $r_i$ at least that for
$r_j$, with strict inequality when their exponents differ. Distinct
labels have different factorizations, and all their prime factors
are at most $N$. Hence
\begin{equation}\label{geo:eq-score-gap}
 s_i(r_j)<s_i(r_i)\qquad(j\ne i).
\end{equation}
Choose a state $z$ maximizing $s_i(u_z)$, and among the maximizers
choose one maximizing $v_q(c_z)$. For the pair $(i,z)$, the rank
equality in Lemma~\ref{lem:rank-content-block} gives
\begin{equation}\label{geo:eq-score-transfer}
 s_i(u_{z'})-s_i(u_z)=s_i(r_i)-s_i(r_j).
\end{equation}
Maximality forces $j=i$. It then gives $u_{z'}=u_z$, so the tie-breaking
choice yields $v_q(c_{z'})\le v_q(c_z)$. The content divisibility gives
$v_q(w_i)\le3v_q(D)+v_q(v_i)$. This holds at every prime $q$, proving
$w_i\mid D^3v_i$. The maximizing state may depend on $q$. The forced
label $i$ does not, even if $q$ divides both $D$ and a dimension label.
\end{proof}

\begin{lem}[Short squarefree labels]\label{lem:short-squarefree}
For every integer $n\ge1$ there are $n$ distinct positive squarefree
integers at most $4n$. Their sum is at most $4n^2$.
\end{lem}
\begin{proof}
Set $N=4n$. The nonsquarefree integers up to $N$ lie in the union of
the multiples of $m^2$, $m\ge2$. The number of multiples of $4$ is
$n$. For $m\ge3$,
\begin{equation}\label{geo:eq-squarefree-count}
 \left\lfloor\frac{N}{m^2}\right\rfloor
 \le\left\lfloor\frac{N}{m-1}\right\rfloor
       -\left\lfloor\frac{N}{m}\right\rfloor,
\end{equation}
because $1/m^2+1/m\le1/(m-1)$ and
$\lfloor a\rfloor+\lfloor b\rfloor\le\lfloor a+b\rfloor$.
Summing telescopes to at most $2n$ further
exclusions. At least $n$ numbers remain. Choose any $n$ of them.
\end{proof}

\begin{thm}[Uniform format and coefficient bounds]
\label{thm:fixed-format}
For a fixed label set $V$ of size $n\ge1$, one can choose an integer
$R\le4n^2$ and a format $n\times R\times R$ before seeing the table,
such that every positive table $\delta$ satisfying
\eqref{eq:principal-conditions} has a realization
\eqref{eq:principal-table} in that format. If every entry of $\delta$
is at most $H$, every tensor coefficient has absolute value at most
$H^3$. A scalar catalyst suffices for all feasible conversions in this
construction, and their lower bounds hold against every catalyst.
\end{thm}
\begin{proof}
Choose distinct squarefree labels $r_i\le4n$ once, using
Lemma~\ref{lem:short-squarefree}, and let $R=\sum_ir_i$.
Use the tensor
\begin{equation}\label{geo:eq-row-tensor}
 X_x=F_{w(x)},\qquad w_i(x)=\delta(x,i)^3.
\end{equation}
Proposition~\ref{prop:squarefree-labels} says that denominator $D$ is
feasible exactly when $\delta(x,i)^3\mid D^3\delta(y,i)^3$ for
every $i$, equivalently when $\delta(x,i)\mid D\delta(y,i)$.
At $i=y$ this implies $\delta(x,y)\mid D$.
Conversely, that divisibility and \eqref{eq:principal-conditions} give
the coordinate conditions for every $i$. The two copy sites each have dimension
$R=\sum_i r_i\le4n^2$. There are $nR^2$ coefficient positions in the
dense format. Each entry is zero or a cube $\delta(x,i)^3\le H^3$,
and each tensor has a nonempty block of weight one.
\end{proof}

\begin{rem}\label{geo:rem-spectrum-strength}
The conclusion concerns all positive denominators, including those
divisible by every prime used in the dimension labels. It does not
assert that arbitrary tensor spectra are principal. The divisibility
triangle is stronger than the numerical multiplicative triangle:
the symmetric table with diagonal one and off-diagonal values
$\delta(1,2)=\delta(2,3)=2$, $\delta(1,3)=3$ satisfies the latter,
but $3\nmid4$ excludes it from the former.

For a concrete nonprincipal spectrum take the two-label table with
off-diagonal entries $2$ and markers $3,5$ in Lemma~\ref{lem:marked-minimum}.
From $\Delta(3,40)$ to $\Delta(24,5)$ the least denominator is $2$.
Yet $15$ is feasible. Swap the two coordinates at all three sites, then
apply $\operatorname{diag}(2025,5625)$ at the first site. The new weights
are $(40\cdot2025,3\cdot5625)=15^3(24,5)$. Here the target marker divides
the denominator, outside the range of \eqref{geo:eq-marked-window}.
\end{rem}

\section{Further questions}\label{sec:questions}
The quadratic criterion is local at each prime, but products with different directions may combine several local constraints. The Hamming theorem avoids this interaction by its coprimality hypothesis. Determining the exact spectrum for arbitrary mixed products requires a new argument; multiplying their discriminants is not sufficient evidence for a formula.

For finite principal spectra, the construction uses quadratic growth of two local dimensions. It is natural to ask for the smallest format that works uniformly for every admissible table on $n$ labels. A separate question is which nonprincipal families of upward-closed denominator sets satisfy sufficient compatibility conditions for simultaneous realization. Theorem~\ref{thm:principal} answers only the principal case. These questions concern fixed, exact arithmetic resources; no limiting catalyst or approximate return is involved in the results proved here.

\medskip\noindent\textbf{Acknowledgments and disclosures.}
ChatGPT Pro and Codex assisted with the derivations, independent proof
checks, formalization and editing. Some parts, but not all, of the mathematical proof have been read and understood by a human. The text is licensed under CC BY 4.0 and the accompanying
Lean sources under Apache-2.0.

\clearpage
\begingroup
\small\raggedright
\bibliographystyle{plain}
\bibliography{references}
\endgroup
\end{document}